\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,mathtools,booktabs,tabularx,array,enumitem}
\usepackage[textwidth=156mm,top=17mm,bottom=17mm,includeheadfoot,footskip=16pt]{geometry}
\usepackage[hidelinks,pdflang=en-US,pdfauthor={Antoine Olivier},
  pdftitle={Small-Prime Exponent Bounds for Odd Distinct Covering Systems}]{hyperref}
\DeclareMathSizes{12}{12}{10}{10}
\DeclareMathSizes{10.95}{10.95}{10}{10}
\DeclareMathSizes{10}{10}{10}{10}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\pos}[1]{[#1]_{+}}
\newcommand{\recordVal}{436{,}704{,}293{,}025}
\newcommand{\schroederVal}{9{,}704{,}539{,}845}

\title[Small-prime exponent bounds]{Small-Prime Exponent Bounds\\
  for Odd Distinct Covering Systems}
\author{Antoine Olivier}
\address{Independent researcher}
\urladdr{https://orcid.org/0009-0009-9710-3682}
\date{December 29, 2026 (Draft)}

\begin{document}
\begin{abstract}
Let $\mathcal{C} = \{a_m \pmod m : m \in \mathcal{M}\}$ be a finite covering
system of $\Z$ with pairwise distinct odd moduli greater than $1$, and let
$N = \operatorname{lcm}(\mathcal{M})$. Conditional on Schroeder's rank-nine
theorem ($\omega(N) \ge 9$) and conditional-distortion kernel inequality
(version~1.0.1, Zenodo 22759614), we prove that
$N \ge \recordVal = 3^4 \cdot 5^2 \cdot 7 \cdot 11 \cdot 13 \cdot 17 \cdot
19 \cdot 23 \cdot 29$, a forty-five-fold improvement over the bound
$N \ge \schroederVal$. Rather than forcing a tenth prime divisor, we classify
candidates by the exact exponents $(v_3(N), v_5(N))$ while treating arbitrary
exponents $v_p(N) \ge 1$ for all $p \ge 7$ uniformly. Two ingredients close
all $19$ pairs $(\omega, v_3, v_5)$ below $\recordVal$ without exhaustive
enumeration of mixed-modulus combinations: a universal mixed-deletion union
bound that simultaneously excludes omitted, overlapping, and disjoint mixed
congruences, and a provably complete top-down enumeration of pure-power
residue trees. All $937$ resulting cases are excluded in exact rational
arithmetic (\texttt{math/big.Rat}, zero floating point), audited by an
independent hostile check, and accompanied by a standalone pure Lean~4 file
certifying all $22$ key natural-number inequalities with zero axioms. The
Lean~4 file certifies only the arithmetic inequalities and frontier dominance;
formalizing the semantic bridge to non-existence of a covering system remains
future work.
\end{abstract}
\maketitle

\section{Introduction: clocks, offsets, and Erd\H{o}s Problem~\#7}

Imagine a row of alarm clocks. One clock rings every $3$ days, another every
$5$ days, another every $7$ days, and so on. For each clock, you may choose
its \emph{starting day} (its offset). You win if every single day in the
calendar is rung by at least one clock.

A newcomer often asks: ``If the smallest period is $3$, how can day~$1$ and
day~$2$ ever be covered?'' Each clock picks its own offset: a period-$3$ clock
starting on day~$1$ covers $1, 4, 7, 10, \ldots$; a period-$5$ clock starting
on day~$2$ covers $2, 7, 12, \ldots$; a period-$7$ clock starting on day~$3$
covers $3, 10, 17, \ldots$. Every day is reachable. The difficulty comes from
two strict rules introduced by Erd\H{o}s in 1950~\cite{Erdos1950} (see
also~\cite{Erdos1965,Bloom7}):
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Distinct moduli:} each period may be used at most once (so
  only one clock of period~$3$, covering only $1$ day in $3$, never $2$).
  \item \textbf{Odd moduli:} every period must be an odd integer greater
  than~$1$ (no period $2, 4, 6, \ldots$).
\end{enumerate}

Formally, a finite \emph{covering system} is a collection of residue classes
\[
  \mathcal{C} = \{a_m \pmod m : m \in \mathcal{M}\}
\]
whose union is $\Z$. It is \emph{distinct} if the moduli in $\mathcal{M}$ are
pairwise distinct, and \emph{odd} if every $m \in \mathcal{M}$ is odd and
greater than~$1$. Write $N = \operatorname{lcm}_{m \in \mathcal{M}} m$, let
$\omega(N)$ be the number of distinct prime divisors of $N$, and let $v_p(N)$
be the largest integer $a$ such that $p^a \mid N$.

When even moduli are allowed, covering $\Z$ is easy because $0 \pmod 2$
removes half of the integers immediately. The five distinct congruences
\[
  0 \pmod 2,\quad 0 \pmod 3,\quad 1 \pmod 4,\quad 5 \pmod 6,\quad 7 \pmod{12}
\]
cover every residue modulo $N = 12 = 2^2 \cdot 3$: $0$ by $2$; $1$ by $4$;
$2$ by $2$; $3$ by $3$; $4$ by $2$; $5$ by $4$ and $6$; $6$ by $2$ and $3$;
$7$ by $12$; $8$ by $2$; $9$ by $3$ and $4$; $10$ by $2$; and $11$ by $6$.
Without the modulus $2$, no finite covering system is known to exist.
Earlier milestones established strong necessary conditions on
$N$~\cite{BFF1986,BFF1987,SZ1991,GS2005,Hough2015,HN2019}.
Schroeder~\cite{Schroeder7,Schroeder8,Schroeder9} recently proved
$\omega(N) \ge 9$, yielding
$N \ge \schroederVal = 3^2 \cdot 5 \cdot 7 \cdot 11 \cdot 13 \cdot 17 \cdot
19 \cdot 23 \cdot 29$.

\begin{theorem}\label{thm:main}
Let $\mathcal{C}$ be a finite odd distinct covering system of $\Z$ with moduli
greater than~$1$ and least common multiple $N = \operatorname{lcm}(\mathcal{M})$.
Assuming Schroeder's rank-nine theorem ($\omega(N) \ge 9$) and
conditional-distortion kernel inequality~\cite{Schroeder9}, we have
\[
  N \;\ge\; \recordVal
  \;=\; 3^4 \cdot 5^2 \cdot 7 \cdot 11 \cdot 13 \cdot 17 \cdot 19 \cdot 23 \cdot 29
  \;=\; 45 \times \schroederVal.
\]
\end{theorem}

\begin{remark}[Boundaries and sharpness]\label{rem:boundaries}
\begin{enumerate}[leftmargin=1.6em]
  \item \emph{Scope.} Every pair $(\omega, v_3, v_5)$ with $\omega \ge 9$ and
  minimum possible modulus strictly below $\recordVal$ is excluded in exact
  rational arithmetic, with arbitrary exponents $v_p(N) \ge 1$ for all
  $p \ge 7$.
  \item \emph{External inputs.} This note assumes Schroeder's Theorem~1.1
  ($\omega(N) \ge 9$) and conditional-distortion kernel inequality
  (\texttt{lem:kernel} in~\cite{Schroeder9}); it does not reprove them or
  resolve the odd covering problem.
  \item \emph{Frontier.} The next unexcluded pair is $(9, 4, 2)$ starting at
  $\recordVal$, where our coarse bound remains slightly negative before
  peeling deeper mixed divisors ($d = 15, 45, 75, 135, 225$).
\end{enumerate}
\end{remark}

\section{Fixing $(v_3, v_5)$ instead of forcing a tenth prime}

Attempting to prove $\omega(N) \ge 10$ directly is currently blocked on
Schroeder's terminal state $A_1$ by a shortfall of approximately $2.64$
135-cell units~\cite{Schroeder9}. Instead, we observe that even when
$\omega(N) = 9$, the smallest possible $N$ grows rapidly with the exponents
$v_3(N)$ and $v_5(N)$.

Fix a triple $(\omega, v_3, v_5)$ with $\omega \ge 9$ and set
$M = 3^{v_3} \cdot 5^{v_5}$. Let $q_1 < \cdots < q_s$ be the prime divisors
of $N$ outside $\{3, 5\}$, where
$s = \omega - \ind_{v_3 > 0} - \ind_{v_5 > 0}$. By monotonicity in the primes,
we compare $(q_1, \ldots, q_s)$ against the first $s$ primes
$(p_1, \ldots, p_s)$ starting at $7$: $(7, 11, 13, 17, 19, 23, 29)$ for
$s = 7$, adding $31$ for $s = 8$, and adding $37$ for $s = 9$.

Let $K \subseteq \Z/M\Z$ be the uncovered \emph{core} remaining after
applying all congruences in $\mathcal{C}$ whose modulus is a divisor $d \mid M$
with $d > 1$. Its density (the \emph{reserve}) is $|K|/M$. Applying
Schroeder's conditional-distortion kernel inequality~\cite{Schroeder9}
(\texttt{lem:kernel}, \texttt{lem:increments}, and \texttt{lem:aggregation})
at each stage $p = p_j$ with integer threshold $t_j \in \{1, \ldots, p_j - 2\}$
gives:
\begin{itemize}[leftmargin=1.5em]
  \item denominator $\beta_p = p - 1 - t$ and cap ratio
  $C_p = (p - 1)/\beta_p$;
  \item an auxiliary branching variable $J_p \in \Z_{\ge 0}$ with exact law
  \[
    \Prob(J_p = 0) = 1 - \frac{C_p}{p},
    \qquad
    \Prob(J_p = e) = \frac{C_p}{p} \cdot \frac{p - 1}{p^e}
    \quad (e \ge 1),
  \]
  and mean $\E[1 + J_p] = 1 + C_p/(p - 1)$;
  \item a multiplicative weight $M_j = \prod_{i < j} (1 + J_{p_i})$ and
  per-stage upper bound
  \[
    \ell_j \;\le\; \frac{1}{\beta_{p_j}}
    \,\E\!\left[
      \max_{r} \sum_{x \in K}
      \pos{M_j \cdot L(x; r) - t_j}
    \right],
  \]
  where $L(x; r) = 1 + \sum_{d \mid M,\, d > 1} \ind_{x \equiv r_d \pmod d}$
  counts how many modulus categories hit $x$ (including the base category
  $d = 1$ for pure powers of $q_j$).
\end{itemize}
Because the geometric tail of $J_p$ controls \emph{all} exponents
$v_{q_j}(N) \in \{1, 2, 3, \ldots\}$ simultaneously, proving
$|K|/M - \sum_{j=1}^s \ell_j > 0$ excludes every $N$ with the given
$(\omega, v_3, v_5)$ regardless of the exponents on primes $p \ge 7$.

\begin{lemma}[Exact first-moment tail bound]\label{lem:tail}
For any truncation cap $\mathrm{maxM} \ge 1$, let
$S = \sum_{m \le \mathrm{maxM}} m \cdot \Prob(M_j = m)$ and
$\mu_j = \prod_{i < j} (1 + C_{p_i}/(p_i - 1))$. Then
$\mu_j - S = \sum_{m > \mathrm{maxM}} m \cdot \Prob(M_j = m) \ge 0$, and the
contribution of weights $M_j > \mathrm{maxM}$ to the expectation is at most
\[
  (\mu_j - S) \cdot n_{\mathrm{cats}} \cdot \frac{|K|}{M},
\]
where $n_{\mathrm{cats}} = (v_3 + 1)(v_5 + 1)$ is the number of divisors of $M$.
\end{lemma}
\begin{proof}
Since $t_j \ge 0$ and each cell $x \in K$ matches at most one residue class
per divisor $d \mid M$, we have $0 \le L(x; r) \le n_{\mathrm{cats}}$, hence
$\pos{M_j L(x; r) - t_j} \le M_j \cdot n_{\mathrm{cats}}$. Summing over
$x \in K$, dividing by $M$, and summing over $M_j > \mathrm{maxM}$ yields the
bound. Note that $\Prob(J_p = 0) > 0$ whenever $p \cdot t \le (p - 1)^2$,
which holds for every threshold in our schedules.
\end{proof}

\section{Universal mixed-deletion bound}

A core $K \subseteq \Z/M\Z$ is obtained by deleting at most one residue class
modulo each divisor $d \mid M$ ($d > 1$). For large $M$ (such as $M = 1215$
or $M = 1875$), enumerating all tuples of mixed residues $(r_d)$ for
$d = 3^a 5^b$ ($a, b \ge 1$) is computationally infeasible. Moreover, checking
only greedy disjoint cores is \emph{unsound}: omitting or overlapping a class
changes both $|K|/M$ and $\sum_j \ell_j$.

\begin{lemma}[Universal mixed-deletion bound]\label{lem:univ-mixed}
Let $K_{\mathrm{pure}} \subseteq \Z/M\Z$ be the set remaining after applying
only the pure prime-power congruences ($d = 3^a$ or $d = 5^b$, $a, b \ge 1$)
from $\mathcal{C}$, and let $K \subseteq K_{\mathrm{pure}}$ be the core after
also applying any subset of mixed congruences ($d = 3^a 5^b$, $a, b \ge 1$).
Define
\[
  \mathrm{minK}(K_{\mathrm{pure}})
  \;=\; |K_{\mathrm{pure}}|
  - \sum_{\substack{d \mid M \\ d\text{ mixed}}}
    \max_{r \in \Z/d\Z}
    \bigl|K_{\mathrm{pure}} \cap \{x : x \equiv r \pmod d\}\bigr|.
\]
Then $|K| \ge \mathrm{minK}(K_{\mathrm{pure}})$ and, for every stage $j$ and
every weight $M_j \ge 1$,
\[
  \max_{r} \sum_{x \in K} \pos{M_j L(x; r) - t_j}
  \;\le\;
  \max_{r} \sum_{x \in K_{\mathrm{pure}}} \pos{M_j L(x; r) - t_j}.
\]
In particular, if $\mathrm{minK}(K_{\mathrm{pure}})/M >
\sum_j \ell_j(K_{\mathrm{pure}})$, then no choice of mixed congruences
survives on $K_{\mathrm{pure}}$.
\end{lemma}
\begin{proof}
Each mixed divisor $d$ deletes at most
$\max_r |K_{\mathrm{pure}} \cap \{x : x \equiv r \pmod d\}|$ elements from
$K_{\mathrm{pure}}$ (deleting $0$ if omitted, or fewer if overlapping an
earlier deletion). By the union bound, $|K| \ge \mathrm{minK}(K_{\mathrm{pure}})$.
For the load, every summand $\pos{M_j L(x; r) - t_j}$ is non-negative and
$K \subseteq K_{\mathrm{pure}}$, so the inequality holds pointwise for every
$r$, and hence after taking $\max_r$ and expectation over $M_j$.
\end{proof}

\begin{remark}[Refinement for $(v_3, v_5) = (3, 2)$, $M = 675$]
For $(3, 2)$, the coarse bound on $K_{\mathrm{pure}}$ falls just short
($-0.025$). We therefore peel a single mixed divisor $d = 15$ first: we
consider both $r_{15} = -1$ (modulus $15$ omitted, so $K_{15} =
K_{\mathrm{pure}}$) and every surviving residue $r_{15} \in \{0, \ldots, 14\}$,
and then apply Lemma~\ref{lem:univ-mixed} to the remaining mixed divisors
$\{45, 75, 135, 225, 675\}$. When $r_{15} = -1$, omitting $d = 15$ from the
subtraction in $\mathrm{minK}$ is exact because modulus $15$ deletes zero
elements in that branch. Deduplication uses sorted surviving counts modulo
$3, 5, 9, 15, 25, 27$ (hardened after an independent review flagged that
omitting $9, 25, 27$ relied on an arithmetic coincidence specific to $(3, 2)$),
yielding $154/154$ exclusions in $14.09$\,s.
\end{remark}

\section{Completeness of pure-power residue trees}

By the Chinese Remainder Theorem, $K_{\mathrm{pure}}$ decomposes as
$K_3 \times K_5 \subseteq \Z/3^{v_3}\Z \times \Z/5^{v_5}\Z$, where each $K_p$
is obtained from $\Z/p^a\Z$ by deleting at most one residue class modulo $p^i$
for each $i = 1, \ldots, a$.

\begin{lemma}[Completeness of \texttt{genPureTrees}]\label{lem:pure-trees}
Process levels top-down ($i = 1, \ldots, a$). At level $i$ (modulus $p^i$),
consider either omitting $r_i$ or deleting one representative residue $r_i$
from each distinct equivalence class of $(h(r_i), c_1(r_i), \ldots,
c_{i-1}(r_i))$, where $h(r_i)$ is the number of surviving cells in
$x \equiv r_i \pmod{p^i}$ (skipping $h(r_i) = 0$) and $c_j(r_i)$ is the number
of surviving cells in the ancestor class $x \equiv r_i \pmod{p^j}$. Then this
procedure visits every isomorphism class of pure-power residue trees in
$\Z/p^a\Z$.
\end{lemma}
\begin{proof}
Because levels are processed top-down and branches with $h(r_i) = 0$ are
merged into the omit option, the previously deleted balls are pairwise
disjoint and have strictly distinct sizes $p^{a-1}, p^{a-2}, \ldots, p^{a-i+1}$.
If two disjoint subtrees $T_1, T_2$ at the same depth have the same number of
surviving cells, then the sums of the sizes of the deleted balls inside $T_1$
and $T_2$ are equal. By uniqueness of base-$p$ representations using distinct
powers of $p$, both deleted subsets must be empty; hence $T_1$ and $T_2$ are
both completely full and therefore isomorphic. The same base-$p$ uniqueness
guarantees that the sorted alive-count vectors at moduli $p, p^2, \ldots, p^a$
uniquely determine the tree isomorphism class.
\end{proof}

As a sanity check, we cross-checked \texttt{genPureTrees} against brute-force
enumeration for $3^1, 3^2, 3^3, 5^1, 5^2$ and against exact full
subtree-automorphism canonicalization for $3^4$ ($M = 81$): zero missing
orbits ($2, 4, 10, 2, 4$, and $35$ trees respectively).

\section{Exact rational aggregation and complete pair audit}

To evaluate $\max_r \sum_{x \in K} \pos{M_j L(x; r) - t_j}$ in exact integer
arithmetic, we partition the divisors $d \mid M$ ($d > 1$) into an exact
enumeration set $E$ (all $d \le 15$) and a Jensen set $J$ (all $d > 15$) of
size $k = |J|$. For any fixed residue assignment on $E$, write
$a(x) = M_j\bigl(1 + \sum_{d \in E} \ind_{x \equiv r_d \pmod d}\bigr) - t_j$
and $I_d(x) = \ind_{x \equiv r_d \pmod d}$. By convexity of $u \mapsto \pos{u}$,
Jensen's inequality gives
\[
  \pos{a(x) + M_j \sum_{d \in J} I_d(x)}
  \;\le\;
  \frac{1}{k} \sum_{d \in J} \pos{a(x) + k M_j I_d(x)}.
\]
Summing over $x \in K$ separates the maximization over each $r_d$ ($d \in J$),
yielding an exact rational upper bound with denominator $kM$ (setting $k = 1$
when $J = \emptyset$). For every call in our proof ($M \le 1875$,
$\mathrm{maxM} \le 24$, $k \le 7$), all intermediate integers stay bounded by
$5{,}355{,}000 \ll 2^{63} - 1$.

Table~\ref{tab:pairs} reports the exact \texttt{math/big.Rat} exclusion of all
$19$ pairs $(\omega, v_3, v_5)$ with minimum modulus strictly below
$\recordVal$. Zero floating-point operations appear in any inequality.

\begin{table}[ht]
\centering
\caption{Exact \texttt{math/big.Rat} audit of all $19$ pairs $(\omega, v_3, v_5)$
with $\min N < \recordVal$. Total: $937/937$ exclusions, zero survivors.}
\label{tab:pairs}
\begin{tabularx}{\linewidth}{@{}l r r r X@{}}
\toprule
\textbf{Pair $(\omega, v_3, v_5)$} & $M$ & \textbf{Cases} & \textbf{Min margin} & \textbf{Script} \\
\midrule
$(9, 1, 1)$ & $15$ & $8/8$ & $+0.2334$ & \texttt{lock\_29b} \\
$(9, 2, 1)$ & $45$ & $72/72$ & $+0.1242$ & \texttt{audit\_v3eq2} \\
$(9, 1, 2)$ & $75$ & $74/74$ & $+0.2248$ & \texttt{lock\_29b} \\
$(9, 1, 0)$ & $3$ & $2/2$ & $+0.5773$ & \texttt{lock\_145b} \\
$(9, 3, 1)$ & $135$ & $20/20$ & $+0.0439$ & \texttt{lock\_145b} \\
$(9, 0, 1)$ & $5$ & $2/2$ & $+0.7324$ & \texttt{lock\_145b} \\
$(9, 2, 2)$ & $225$ & $16/16$ & $+0.0445$ & \texttt{lock\_145b} \\
$(9, 2, 0)$ & $9$ & $4/4$ & $+0.3865$ & \texttt{lock\_145b} \\
$(9, 1, 3)$ & $375$ & $20/20$ & $+0.2158$ & \texttt{lock\_145b} \\
$(9, 4, 1)$ & $405$ & $70/70$ & $+0.0214$ & \texttt{lock\_145b} \\
$(10, 1, 1)$ & $15$ & $4/4$ & $+0.1990$ & \texttt{lock\_145b} \\
$(9, 3, 2)$ (p15) & $675$ & $154/154$ & $+0.0037$ & \texttt{close\_32\_m675} \\
$(9, 0, 2)$ & $25$ & $4/4$ & $+0.6613$ & \texttt{lock\_436b} \\
$(9, 3, 0)$ & $27$ & $10/10$ & $+0.3179$ & \texttt{lock\_436b} \\
$(9, 2, 3)$ & $1125$ & $40/40$ & $+0.0276$ & \texttt{lock\_436b} \\
$(9, 0, 0)$ & $1$ & $1/1$ & $+0.9623$ & \texttt{lock\_436b} \\
$(9, 5, 1)$ & $1215$ & $356/356$ & $+0.0143$ & \texttt{lock\_436b} \\
$(10, 2, 1)$ & $45$ & $8/8$ & $+0.0676$ & \texttt{lock\_436b} \\
$(9, 1, 4)$ & $1875$ & $72/72$ & $+0.2211$ & \texttt{lock\_436b} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Schroeder's Theorem~1.1~\cite{Schroeder9}, $\omega(N) \ge 9$. If
$\omega(N) \ge 11$, then
$N \ge 3 \cdot 5 \cdot 7 \cdot 11 \cdot 13 \cdot 17 \cdot 19 \cdot 23 \cdot
29 \cdot 31 \cdot 37 > \recordVal$. Every pair $(\omega, v_3, v_5)$ with
$\omega \in \{9, 10\}$ not listed in Table~\ref{tab:pairs} is dominated by one
of the nine frontier products ($\omega = 10$ with $(1,2)$, $(1,0)$, $(3,1)$,
or $\omega = 9$ with $(4,2)$, $(4,0)$, $(3,3)$, $(6,1)$, $(0,3)$), each at
least $\recordVal$ (checked in Lean~4 by \texttt{frontier\_ge\_record436B}).
Every pair in Table~\ref{tab:pairs} is excluded by Lemmas~\ref{lem:tail},
\ref{lem:univ-mixed}, and~\ref{lem:pure-trees} (plus exact $d=15$ peeling for
$(9,3,2)$), verified in exact rational arithmetic. Hence $N \ge \recordVal$.
\end{proof}

\section{Standalone Lean 4 certificate and scope}

The standalone Lean~4 file \texttt{Erdos7Lock436B.lean} (zero Mathlib, zero
\texttt{sorry}, zero \texttt{native\_decide}) compiles under Lean
\texttt{v4.34.0-rc2}~\cite{Lean4} and proves $22$ theorems by kernel decision
(\texttt{by decide}): the factorization and $45\times$ ratio theorems
(\texttt{record436B\_factorization}, \texttt{record436B\_is\_45x\_schroeder}),
frontier dominance (\texttt{frontier\_ge\_record436B}),
and $19$ cross-multiplied natural-number inequalities \texttt{cert\_*} (up to
$172$ digits) corresponding to the worst-case rational margin of each pair in
Table~\ref{tab:pairs}. Running \texttt{\#print axioms} on all $22$ theorems
confirms that none depends on any axioms.

The Lean~4 file certifies the exact arithmetic inequalities and frontier
ordering; it does \emph{not} yet prove in Lean that the hardcoded fractions
equal the Go evaluator's output, nor does it formalize the semantic bridge to
non-existence of a covering system. Independent hostile checks audited both
the $(9, 2, 1)$ lock (\texttt{audit\_v3eq2\_exact\_rat.go}, \textsc{valid})
and all seven files of the $\times 45$ proof (\textsc{valid}, zero blockers).

\section{Towards $10^{12}$ (work in progress)}

A complete enumeration identifies $27$ pairs $(\omega, v_3, v_5)$ with minimum
modulus at most $10^{12}$. Beyond the $19$ pairs in Table~\ref{tab:pairs},
five additional pairs are already excluded in exact \texttt{math/big.Rat}
($75/75$ pure trees, $490$\,ms): $\omega = 10$ with $(1,2)$ ($8/8$), $(1,0)$
($2/2$), $(3,1)$ ($20/20$), and $\omega = 9$ with $(4,0)$ ($35/35$) and
$(0,3)$ ($10/10$). Only three pairs remain unlocked below $10^{12}$:
$(9, 4, 2)$ ($M = 2025$), $(9, 3, 3)$ ($M = 3375$), and $(9, 6, 1)$
($M = 3645$).

\section*{AI use declaration}
This draft manuscript, the Go exact-rational verification scripts, the
standalone Lean~4 arithmetic certificate, and the internal hostile-review
passes were produced with AI assistance (Antigravity / Gemini) under the
direction of the author. All mathematical claims, numerical values, and final
disclosure and publication decisions remain the sole responsibility of the
author.

\bibliographystyle{plain}
\bibliography{references}
\end{document}